\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\hypersetup{pdftitle={The inverse trees of reverse-and-add palindromes},
  pdfauthor={Bogdan Dumitru},
  pdfkeywords={reverse-and-add, palindromes, inverse trees, finite automata, Lychrel numbers},
  pdflang={en},bookmarksnumbered=true}
\newenvironment{resulttable}[2]{%
  \begin{center}\begin{minipage}{\linewidth}
  \normalfont\small\centering
  \captionof{table}{#2}\label{#1}%
}{\end{minipage}\end{center}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\N}{\mathsf{N}}
\newcommand{\G}{\mathsf{G}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\PL}{\mathcal P_L}
\newcommand{\ww}{\texttt{00100}}
\newcommand{\uu}{\texttt{002010}}
\newcommand{\uuu}{\texttt{0020101}}
\newcommand{\vv}{\texttt{0040202010}}
\newcommand{\vvv}{\texttt{00402020101}}
\newcommand{\rate}{\frac{1}{2\sin(\pi/42)}}
\newcommand{\core}{\mathcal C}
\newcommand{\past}{\mathcal F}
\title{The inverse trees of reverse-and-add palindromes}
\author{Bogdan Dumitru}
\newcommand{\authoraddress}[2]{%
  \par\noindent #1\\
  Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
  \textit{Email address:} \href{mailto:#2}{\nolinkurl{#2}}\par\medskip}
\newcommand{\authoraddresses}{%
  \par\bigskip{\small
  \authoraddress{Bogdan Dumitru}{bogdan.dumitru@fmi.unibuc.ro}}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Reverse-and-add maps a positive integer to the sum of that integer
and its digit reversal. We count the distinct \(L\)-digit palindromes
that can be reached in \(k\) steps from some positive integer.

In decimal, the fraction of these palindromes also reachable in
\(k+1\) steps decays exponentially in \(L\) for \(k=1,2,3,4\)
and \(6\). At \(k=5\) it tends to a positive limit at each length
parity. At depths five and six the counts grow by the same asymptotic
factor \(1/(2\sin(\pi/42))\) per two additional digits. We derive this
factor from a graph with ten states. The same statements hold if we
count only paths with no earlier palindrome.

As \(L\) grows in any fixed base \(b\ge3\), almost every palindrome
reachable in one step has exponentially many one-step predecessors
and no two-step predecessor.
\end{abstract}

\section{How far back can a palindrome be traced?}\label{s:intro}

Fix a base \(b\ge2\) and put \(R(x)=x+\rev_b(x)\), where
\(\rev_b(x)\) reverses the ordinary base-\(b\) digits of a positive
integer \(x\). A \emph{parent} of \(P\) is a solution of \(R(x)=P\).
A \emph{history} of length \(k\ge1\) is a path from a seed \(x\) to
\(P=R^k(x)\). We call \(x\) a \(k\)-step ancestor of \(P\).
A history is a \emph{first visit} if \(P\) is a palindrome and
neither the seed nor any intermediate integer is a palindrome.

In decimal, \(1111\) has ten parents, including \(605\) and \(1010\)
\cite{gris7}.
Its longest first visit takes three steps, for example
\(59\mapsto154\mapsto605\mapsto1111\). Allowing earlier palindromes
extends the longest history to eight steps, starting at \(1\).
Testing the integers below \(1111\) gives both lengths.

Since \(R(x)>x\), all ancestors of \(P\) are smaller than \(P\).
Each has a unique path to \(P\), so they form a finite tree
with \(P\) at its root. Its height is
\[
  H(P)=\max\{k\ge0:P=R^k(x)\text{ for some positive integer }x\}.
\]
Write \(L=2h+r\), \(r\in\{0,1\}\),
and let \(\PL\) be the set of \(L\)-digit palindromes. A target
in \(\PL\) is \emph{reachable} if it has a parent. We count each
target once, regardless of the number of histories, in
\[
 A_k(L)=\#\{P\in\PL:H(P)\ge k\}.
\]
Truncating a longer history gives a history of length \(k\).
Thus \(A_k(L)\) counts the targets with a \(k\)-step ancestor.
Let \(S_k(L)\) count those with a \(k\)-step first visit, and let
\(B_L\subseteq\PL\) consist of targets with an ancestor of fewer
than \(L\) digits at any depth.

\begin{theorem}[Typical inverse tree]\label{t:shape}
Fix \(b\ge3\) and choose \(P\) uniformly among reachable
\(L\)-digit palindromes. With probability \(1-O_b(e^{-c_bh})\)
for some \(c_b>0\), \(P\) has height one and all its parents
have \(L\) digits. If \(D(P)\) counts its parents, then as \(h\to\infty\),
\[
    D(P)^{1/h}\ \longrightarrow\ (b!)^{1/b}
    \quad\text{in probability}.
\]
For each fixed \(\varepsilon>0\), the probability that
\(\log D(P)/h\) differs from its limit by at least \(\varepsilon\)
decays exponentially in \(h\).
\end{theorem}

For example, \(400100001004\) has eight decimal parents and no
grandparent. One parent is \(400100000000\). Among all decimal
palindromes the share with a grandparent falls from about
\(40.63\%\) at 100 digits to \(2.37\%\) at 1,000 digits.

\begin{theorem}[The first six decimal generations]\label{t:main}
For \(1\le k\le6\) and \(r\in\{0,1\}\), there are positive
\(d_{k,r}\) and rates \(\Lambda_k\) such that, for some \(0<\theta<1\),
\[
 \begin{aligned}
 A_k(2h+r)&=d_{k,r}\Lambda_k^h(1+O(\theta^h)),\\
 S_k(2h+r)&=d_{k,r}\Lambda_k^h(1+O(\theta^h)).
 \end{aligned}
\]
The rates satisfy
\[
 10=\Lambda_1>\Lambda_2>\Lambda_3>\Lambda_4>
 \Lambda_5=\Lambda_6=\rho,\qquad
 \rho=\rate=6.6907449998\ldots .
\]
Moreover \(A_7(2h+r)=O((\theta\rho)^h)\), increasing \(\theta<1\)
if necessary. Consequently \(A_{k+1}/A_k\) and \(S_{k+1}/S_k\) decay
exponentially for \(k=1,2,3,4,6\), while at \(k=5\) both tend to the
positive limit \(\tau_r=d_{6,r}/d_{5,r}\).
\end{theorem}

The proof shows that \(\tau_r\) is positive without computing it.
Exact integer bounds, obtained by the programs that accompany this
paper, give \(0.154608<\tau_r<0.154609\) at both parities.

A \emph{route} records, in order, whether each step gains one digit
(\(\G\)) or preserves length (\(\N\)). Almost all decimal targets
in \(B_L\) admit a \(\G\N\) history. As Table~\ref{tab:rates} shows,
prepending three or four \(\N\) steps preserves the growth rate.
Five consecutive \(\N\) steps are impossible, and targets with a
history containing two gains have smaller growth rate.
\begin{resulttable}{tab:rates}{Routes contributing the leading term
to the counts of distinct decimal targets \(A_k(L)\) and \(S_k(L)\).
The growth factor is per two additional target digits at fixed length
parity. In chronological order, \(\N\) preserves length and \(\G\)
adds one digit.}
\begin{tabular}{cclc}
\toprule
Depth \(k\)&Route&Growth factor \(\Lambda_k\)&Proof in section\\\midrule
 1&\(\N\)&\(10\)&\ref{s:tree}\\
 2&\(\N^2\)&\(9.9372075\ldots\)&\ref{s:second}\\
 3&\(\N^3\)&\(9.8807410\ldots\)&\ref{s:fourth}\\
 4&\(\N^4\)&\(9.63<\Lambda_4<\Lambda_3\)&\ref{s:fourth}\\
 5&\(\N^3\G\N\)&\(6.6907449\ldots\)&\ref{s:plateau}\\
 6&\(\N^4\G\N\)&\(6.6907449\ldots\)&\ref{s:plateau}\\\bottomrule
\end{tabular}
\end{resulttable}
The share of \(B_L\) with height above six tends to zero
exponentially. To decide membership in \(B_L\), it suffices to search
the first five generations (Theorem~\ref{t:horizon}).

\paragraph{Related work and method.}
Trigg studied palindrome hits and merging trajectories \cite{trigg,trigg2}.
Griswold described one-step decimal targets and grouped their
predecessors by length \cite{gris5,gris7,gris8}. Ando characterized
additions into palindromes for \(b\ge3\) \cite{ando}. Yu bounds
early hits for a uniform decimal seed of fixed length and proves
rationality of the carry-weighted first-hit series at fixed depth
\cite{yu}. We fix the terminal length and count distinct endpoints.

We read digits from both ends, as in automata for sums of
palindromes \cite{rss}. One set of possible carries per prefix
keeps histories with a common target together. A ten-state graph
gives the common rate at depths five and six (Section~\ref{s:gn}).

\section{The last increase in length}
\label{s:width}

\begin{theorem}[Shorter ancestors]\label{t:horizon}
For \(b\ge2\) and \(L\ge2\), an integer of length \(L\) is reachable
from a shorter seed if and only if it can be reached from an
\((L-1)\)-digit seed by a path of the form \(\G\N^t\) with
\(0\le t\le\lceil\log_2 b\rceil\).
In particular, testing the first five inverse generations suffices in
decimal. The same bound holds when the target must be the first
palindrome visited. Moreover, no history contains more than
\(\lceil\log_2 b\rceil\) consecutive \(\N\) steps.
\end{theorem}
\begin{proof}
Lengths are nondecreasing and an addition gains at most one digit.
Take the step that first enters length \(L\). From that point to the
target, every step has the same width. For an \(L\)-digit number \(x\)
let \(q(x)\) be the sum of its leading and trailing digits, as in
Yu's analysis of decimal length increases \cite{yu}. For an
\(\N\) step, \(q(x)\le b-1\). The units digit of \(R(x)\) is \(q(x)\)
and its leading digit is \(q(x)+c\), where \(c\in\{0,1\}\) is the carry
into the leading column. Thus \(q(R(x))\ge2q(x)\).

The input to the last of \(t\ge1\) consecutive \(\N\) steps has
\(q\ge2^{t-1}\), since \(q\ge1\) for every positive integer. Hence
\(2^{t-1}\le b-1\) and \(t\le1+\lfloor\log_2(b-1)\rfloor
=\lceil\log_2 b\rceil\). This applies to the steps that follow the gain.
Conversely, the input to any such gain is itself a shorter seed. Taking
the suffix of a first-visit path preserves the first-visit condition.
\end{proof}

\section{Local obstructions and the first generation}\label{s:tree}
From now on \(b\ge3\). We first determine which carries are
compatible with a palindromic output. The answer lets us read
an inverse history from the two ends of the digit string and
gives short digit patterns that exclude a grandparent.

Write an input's \(d\) digits in increasing order of place as \(x_i\).
Its reversal is padded to the same width for column addition.
The raw sums \(s_i=x_i+x_{d-1-i}\) are symmetric. With incoming
carry \(c_i\), the output digit in column \(i\) is
\((s_i+c_i)\bmod b\) and \(c_{i+1}=\lfloor(s_i+c_i)/b\rfloor\).
The units carry \(c_0\) is zero.

\begin{lemma}[One-step characterization {\cite{ando}}]\label{l:one}
An addition into a palindrome of the same width is carry-free.
An addition into a palindrome one digit longer has all raw sums in
\(\{0,b+1\}\), with outer sum \(b+1\). Its output digits are
\(p_i=q_i+q_{i-1}\), where \(q_i=s_i/(b+1)\) are symmetric zeros
and ones, extended by zeros at either end.
\end{lemma}
\begin{proof}
In the first case, equality of reflected output digits gives equality
of the incoming carries at those columns, since the raw sums agree.
Their outgoing carries consequently agree too. Thus
\(c_i=c_{d-1-i}\) and \(c_{i+1}=c_{d-i}\), giving \(c_1=c_d=0\)
and \(c_{i+1}=c_{i-1}\) for \(1\le i<d\).

In the second case the two outside digits are 1. The raw outer sum
is \(1\bmod b\) and must generate a leading carry. As \(b\ge3\),
this forces \(s_0=b+1\). If \(s_{i-1}\in\{0,b+1\}\), its outgoing
carry is respectively 0 or 1, so \(s_{i-1}\equiv c_i\bmod b\).
Equality of output digits in columns \(i,d-i\) gives
\(s_i\equiv c_{d-i}\bmod b\). Here \(c_{d-i}\) leaves a column of
raw sum \(s_i\). A zero carry and residue zero force \(s_i=0\).
A unit carry and residue one force \(s_i=b+1\). Induction proves
the assertion. Writing \(\sum_i s_ib^i=(b+1)\sum_i q_ib^i\)
gives the output formula, since \(q_i+q_{i-1}\le2<b\).
\end{proof}

\subsection{Reading from both ends}\label{s:carry}
Reading a reflected pair fixes two columns at once, but the
carry into the high column depends on digits still to be read.
We therefore keep both possible incoming carries whenever both
remain consistent with the digits already read.

A \emph{cut} records the carries after a number of reflected pairs
have been read, starting at the two ends of the input. Let \(a\)
be the carry entering the next low column and \(e\) the carry
leaving the next high column. Try a common raw sum \(s\) and a carry
\(u\) into the high column. The rule for one pair is
\begin{equation}\label{eq:col}
 \begin{aligned}
 &0\le s\le 2b-2,\qquad
 e=\lfloor(s+u)/b\rfloor,\quad a'=\lfloor(s+a)/b\rfloor,\\
 &\ell=s+a-ba',\qquad v=s+u-be,\qquad (a,e)\longmapsto (a',u).
 \end{aligned}
\end{equation}
All carries are bits. At the outermost pair of the seed require
\(s>0\), so there is a split with a nonzero leading digit. The two
output digits of this pair are \(\ell\) on the low side and \(v\)
on the high side.

For a prescribed route, use one copy of the rule, called a
\emph{layer}, for each intermediate addition. Write \(ae\) for the
pair \((a,e)\). An \(\N\) layer starts at \(00\) and passes the
sum \(\ell+v\) to the next layer. A layer of type \(\G\) starts at \(01\)
with a pending high digit \(z=1\). It passes \(\ell+z\) and replaces
\(z\) by \(v\). The extra leading digit has shifted the high side by
one position. If the last step is \(\N\), Lemma~\ref{l:one} makes
its input sum the next target digit, provided it is less than \(b\).

Call a choice of all current carries and pending digits an \emph{atom}.
A string of target digits determines the set of atoms consistent with
it. On a digit, take the union of the possible successors from the
current set. This deterministic construction counts a string once even
if it has many histories.

To close a layer with an even number of input digits, require
\(a=e\) after its last pair. With an odd number of input digits,
the middle digit \(x\) must satisfy \(2x+a=be+y\), where \(y\)
is the digit emitted by that column. Try all possible seed
centers. If a gain leaves a pending digit, place it on the high
side of any remaining output before processing the next layer.
Continue through the layers and count distinct terminal centers.
These rules suffice because a complete path specifies both
carry chains consistently and each seed pair can be split independently.

\paragraph{An example with a gain.}
Consider \(732189\mapsto1713426\mapsto7956597\). The extra leading
1 of the intermediate number pairs with its units digit 6. The 7
produced at the high end of the first pair meets its partner 2
at the next pair, as shown in Table~\ref{tab:worked}.
\begin{resulttable}{tab:worked}{Decimal addition
\(732189\mapsto1713426\mapsto7956597\). Each row reads one seed
pair from the outside in. Seed digits are listed high first,
output digits low first, and \(z\) is the pending high digit.}
\begin{tabular}{ccccc}
\toprule
Seed pair&Raw sum \(s\)&Initial \((a,e,z)\)&Output \((\ell,v)\)&Target digit \(z+\ell\)\\\midrule
\(7,9\)&16&\(0,1,1\)&\(6,7\)&7\\
\(3,8\)&11&\(1,1,7\)&\(2,1\)&9\\
\(2,1\)&3&\(1,0,1\)&\(4,3\)&5\\\bottomrule
\end{tabular}
\end{resulttable}
The final cut is \((0,0,3)\). The carries meet and the pending 3
doubles to give the center 6.

\subsection{Two short obstructions}\label{s:local}
To rule out a string of target digits we work backwards through
a layer. For a prescribed output sum \(d<b\), Table~\ref{tab:nn}
lists the possible successors from each cut in an \(\N\) layer.
\begin{resulttable}{tab:nn}{Next carry pair \(a'u\) for a
length-preserving layer in base \(b\ge3\). Columns give the current
cut \(ae\). Rows specify the output sum \(d<b\). All raw sums,
including zero, are allowed. The last row adds possibilities
to the applicable parity row.}
\begin{tabular}{lcccc}
\toprule
Output sum & \(00\)& \(01\)& \(10\)& \(11\)\\\midrule
\(0\)&\(00\)&\(10\)&\(\varnothing\)&\(11\)\\
Positive even \(d\)&\(00\)&\(10\)&\(01\)&\(11\)\\
Odd \(d\)&\(01\)&\(11\)&\(00\)&\(10\)\\
Additional choices at \(d=b-1\)&\(\varnothing\)&\(01\)&\(10\)&\(\varnothing\)\\\bottomrule
\end{tabular}
\end{resulttable}
Indeed, if \(a'=e\), then \(u\equiv d-a\pmod2\) and
\(s=be+\lfloor(d-a)/2\rfloor\). The only inadmissible value is
\(-1\) at \(d=0\) from \(10\). Unequal outgoing carries require
\(s=b-1\) and produce \(0,b-1\) in some order, giving the extra edges.

For a \(\G\) layer put \(i=z+a-e\). We call \(i\) the \emph{phase}
of the cut. Phases \(0,\ldots,b-1\) are
\emph{ordinary}. The next phase is \(j=v+a'-u\). If the emitted sum is
\(d=z+\ell\), then
\begin{equation}\label{eq:phase}
 s=j-a'+be,\qquad d=i+j+(b+1)(e-a').
\end{equation}
For \(0\le j<b\) these identities force \(a'=e\).
Indeed \(a'=1,e=0\) would give \(s+a<b\), while \(a'=0,e=1\)
would give \(s+a\ge b\). The two other possible phases are
\(-1\) at \((0,1,0)\) and \(b\) at \((1,0,b-1)\). As destinations
they require \(d=i+b\) and \(d=i-1\), respectively, by the range of
\(s\).

\begin{lemma}\label{l:local}
The following restrictions on consecutive output sums hold for
any starting cut.
\begin{enumerate}
\item An \(\N\) layer cannot emit \(\texttt{00}k\texttt{00}\) for
any odd digit \(k\).
\item A \(\G\) layer cannot emit \(\texttt{00}k\texttt{00}\) for any
positive digit \(k\), or even \(\texttt{00}k\texttt{0}\) if \(k\ge2\).
\end{enumerate}
\end{lemma}
\begin{proof}
In~Table~\ref{tab:nn} two zeros leave only \(00,11\). An odd digit
then leaves \(01\) or \(10\), neither of which reads two zeros.
For a gain, a zero requires \(z=0\), hence \(i\in\{-1,0,1\}\).
By~\eqref{eq:phase} the possible phase changes on zero are
\(-1\to1,\ 0\to0,\ 1\to b\). Two zeros thus leave phase 0 or \(b\).
At phase \(b\) the only output below \(b\) is \(b-1\), which keeps
phase \(b\). From 0 the digit \(k>0\) leads to phase \(k\).
Another zero is then possible only at \(k=1\), and leads to \(b\).
\end{proof}

\begin{corollary}\label{c:oddword}
If \(\texttt{00}k\texttt{00}\), with \(k\) odd, occurs wholly in
the first \(h\) digits of \(P\in\PL\), then \(P\) has no shorter
parent and no two-step ancestor.
\end{corollary}
\begin{proof}
An addition of type \(\G\) directly into \(P\) cannot produce an
isolated nonzero digit by Lemma~\ref{l:one}. The remaining two-step
possibilities are \(\N\N\) and \(\G\N\). Lemma~\ref{l:local}
excludes both whenever the five digits come from seed pairs.
In \(\G\N\) with \(L=2h\), the last digit of the word might instead
come from the middle digit of the \((2h-1)\)-digit seed. After \(\texttt{00}k\texttt{0}\)
the only possible phase is \(b\). Its pending digit \(b-1\) and
carry pair \(10\) require a positive middle output \(2x+1<b\),
so even this center cannot close without a carry.
\end{proof}

\subsection{Counting parents of a reachable palindrome}

Let \(p_0,\ldots,p_{h-1}\) denote the first \(h\) digits of \(P\)
in order from the leading digit. Assume \(L\ge2\). At even widths every palindrome
has a same-width parent. At odd widths \(L\ge3\) this holds exactly
when the center digit is even. Indeed the center of a carry-free sum
is twice an input digit. In a growing sum of odd output width, the
middle two \(q\)'s coincide, so its center is even as well. Conversely,
the pairs of the target can be split independently without carries and
an even center can be halved. The number of same-width parents is
\[
 D_0(P)=p_0\prod_{j=1}^{h-1}(p_j+1)
 \qquad(P\text{ reachable}).
\]
There are \(p_0\) ways to split the leading pair with a nonzero leading
input digit, and \(p_j+1\) ways to split any other pair.

\begin{proof}[Proof of Theorem~\ref{t:shape}]
Reachability leaves the digits \(p_1,\ldots,p_{h-1}\) independent and
uniform on \(0,\ldots,b-1\). Set \(m=\lfloor(h-1)/5\rfloor\) and
partition the first \(5m\) of these digits into disjoint blocks.
Writing \(s=\lfloor b/2\rfloor\) for the number of odd digits, the
probability that none has the forbidden form is \((1-s/b^5)^m\).
On the complementary event, Corollary~\ref{c:oddword} gives the claimed tree
and \(D(P)=D_0(P)\). The variables \(\log(p_j+1)\) are bounded and
independent, with mean \(\log(b!)/b\). The law of large numbers gives
the limit, and Hoeffding's inequality for the bounded independent
summands gives the stated exponential tail. The leading term
\(\log p_0/h\) tends uniformly to zero.
\end{proof}

In base ten almost every even-length palindrome consequently has
height one. At every odd length \(L\ge3\), exactly half have height
zero and the proportion with height one tends to one half.
At both parities the proportion reachable from \emph{any} shorter
integer, with any number of additions allowed, tends to zero
exponentially. A path of two or more steps would supply a grandparent,
and Corollary~\ref{c:oddword} also excludes a shorter one-step parent.

\section{A gain followed by a carry-free addition}\label{s:gn}

Let \(G_b(L)\) count the distinct palindrome targets on the route
\(\G\N\), allowing earlier palindromes. The first two target digits
fix a phase. Thereafter an edge from phase \(i\) to \(j\) emits
\(i+j\), so the next digit determines \(j\). This removes the
multiplicity of carry paths from the count. We encode these edges
in \(M\), leading digit choices in the row \(\mathbf u\), and
center choices in \(z_0,z_1\). Indices run from \(0\) to \(b-1\).
\begin{equation}\label{eq:triangular}
 \begin{aligned}
 M_{ij}&=\one_{\{i+j<b\}}, &\mathbf u_i&=b-1-i,\\
 (z_0)_i&=\one_{\{2i<b\}}, &(z_1)_i&=
 \begin{cases}
 b-i& b\text{ even},\\
 \lceil (b-i)/2\rceil& b\text{ odd}.
 \end{cases}
 \end{aligned}
\end{equation}
Column \(z_0\) applies when the seed has an even number of digits,
and \(z_1\) when it has an odd number. The seed has \(L-1\) digits,
so the column index is \(1-r\).
In the example of Section~\ref{s:carry}, the first two letters
\(7,9\) leave phase \(9-7=2\). The next letter 5 takes phase 2
to phase 3, which closes with the center 6.

\begin{theorem}[Exact two-step gain count]\label{t:gn}
Let \(n=\lfloor(L-1)/2\rfloor=h-1+r\) count the reflected seed pairs. For \(n\ge2\),
\[
 G_b(2h+r)=\mathbf u M^{n-2}z_{1-r}.
\]
The eigenvalues of \(M\) are
\[
  \rho_{b,t}=\frac{(-1)^t}{2\sin((2t+1)\pi/(4b+2))},
       \qquad 0\le t<b.
\]
Write \(\rho_b=\rho_{b,0}\) and \(\mathbf v_i=\cos((i+1/2)\pi/(2b+1))\).
Then
\[
 G_b(2h+r)=\beta_{b,r}\rho_b^h+O_b(|\rho_{b,1}|^h),
 \qquad
 \beta_{b,r}=\frac{(\mathbf u\mathbf v)(\mathbf v^{\mathsf T}z_{1-r})}
                     {\rho_b^{3-r}\mathbf v^{\mathsf T}\mathbf v}.
\]
\end{theorem}

\begin{proof}
Use the gain atom \((a,e,z)\) of Section~\ref{s:carry}. The sets
\[
 \begin{aligned}
 \core_i&=\{(0,0,i),(1,1,i),(0,1,i+1),(1,0,i-1)\},\\
 F_i&=\{(1,0,i),(1,1,i+1)\}
 \end{aligned}
\]
omit triples whose last coordinate falls outside \([0,b-1]\).
All atoms in \(\core_i\) have phase \(i\). From the leading atom
\((0,1,1)\), the first digit \(x\in\{1,\ldots,b-1\}\) gives
\(F_{x-1}\), using raw sum \(x+b-1\). Table~\ref{tab:phase} gives the
subsequent transitions.
\begin{resulttable}{tab:phase}{Successor sets of gain triples on
route \(\G\N\) in base \(b\ge3\). The next target digit \(d\)
selects a row for the current set. Unlisted cases have empty image.}
\begin{tabular}{ccc}
\toprule
Current set&Condition on \(d\)&Successor set\\\midrule
 \(\core_i\)&\(d\ge i\)&\(\core_{d-i}\)\\
 \(\core_i\)&\(d=i-1\)&\(F_{b-1}\)\\
 \(F_i\)&\(d>i\)&\(\core_{d-i-1}\)\\
 \(F_i\)&\(d=i\)&\(F_{b-1}\)\\\bottomrule
\end{tabular}
\end{resulttable}
On a transition between ordinary
phases \(i,j\) the raw sum is \(j+(b-1)e\), the two output digits
are \(j+a-e\) and \(j+u-e\), and the new cut is
\((e,u,j+u-e)\). Trying the two values of \(u\) gives the table,
with the extra transition to phase \(b\) from~\eqref{eq:phase}.
The only member of \(F_{b-1}\) is \((1,0,b-1)\).
It can only loop and cannot close at either center.

Thus the first two digits are \(x,y\) with \(1\le x\le y<b\).
They leave \(\core_{y-x}\), and \(b-1-i\) such ordered pairs
have \(y-x=i\). This gives the leading row \(\mathbf u\).
From then on an edge \(i\to j\) emits \(i+j\). A digit string
therefore determines its entire phase path. For an even-length
seed, \(a=e\) is required and the single possible middle digit is
\(2i<b\). For an odd-length seed, a middle digit \(m\) satisfying
\(\lfloor(2m+a)/b\rfloor=e\) gives the final pair digit
\(i+2m-(b-1)e<b\). This is at least \(i\). The atoms with \(a=e\)
supply all offsets \(0,\ldots,b-1-i\) for even \(b\) and all even
offsets in that range for odd \(b\). In the latter case the formula
itself excludes odd offsets. This gives the two center columns
in~\eqref{eq:triangular}.

For \(\alpha=(2t+1)\pi/(2b+1)\), summing cosines gives
\[
 \sum_{j=0}^{b-1-i}\cos((j+\tfrac12)\alpha)
  =\frac{\sin((b-i)\alpha)}{2\sin(\alpha/2)}
  =\rho_{b,t}\cos((i+\tfrac12)\alpha).
\]
The eigenvalues are distinct, and \(\mathbf v\) is positive.
The eigenprojection for \(\rho_b\) is
\(\mathbf v\mathbf v^{\mathsf T}/(\mathbf v^{\mathsf T}\mathbf v)\).
Substituting it into the target count gives the stated coefficient.
\end{proof}

In particular the Frobenius norm gives the useful comparison
\begin{equation}\label{eq:gap}
    2<\rho_b\le\sqrt{b(b+1)/2}<b-\tfrac12\qquad (b\ge3).
\end{equation}

\section{Grandparents and great-grandparents}\label{s:second}

A target with a great-grandparent also has a grandparent.
To show that the former targets are exponentially rarer, we find
a digit string admitted at depth two and forbidden at depth three.

In a deterministic graph we count the labels taking each state to
each other state, including itself, and omit transitions to the
empty set. The resulting adjacency matrix counts paths of each
length through its powers. With a row of legal leading digit counts
and a column of possible center counts, this gives the number of
distinct targets. We call the graph \emph{primitive} if some
positive power of its adjacency matrix has all entries positive.
The following consequence of Perron--Frobenius theory quantifies
the loss from forbidding one path.

\begin{lemma}[Counting and avoidance]\label{l:avoid}
Let \(T\) be a primitive adjacency matrix of spectral radius
\(\xi\). For any nonzero nonnegative row and column \(l,w\),
\[
 lT^n w=c\xi^n+O(\eta^n),\qquad c>0,\quad\eta<\xi.
\]
The number of length-\(n\) paths avoiding a specified finite edge path is
\(O(\eta_1^n)\) for some \(\eta_1<\xi\).
\end{lemma}
\begin{proof}
The first assertion follows from the simple leading eigenvalue and
the spectral gap. Choose \(m\) with \(T^m>0\). For a specified path
of length \(s\), each pair of vertices is connected by a path of
length \(2m+s\) containing it. Deleting these paths decreases every
entry of \(T^{2m+s}\) by at least one, hence by a fixed positive
fraction. Apply the resulting bound in disjoint blocks.
\end{proof}

\begin{theorem}\label{t:three-all}
Fix \(b\ge3\). There are an algebraic integer
\(\lambda_b\in[b-\tfrac12,b)\), positive constants \(c_{b,r}\)
and \(0<\theta_b<1\) such that
\[
  X(2h+r)=c_{b,r}\lambda_b^h(1+O_b(\theta_b^h))
    \quad(X=A_2,S_2),\qquad
  \frac{A_3(L)}{A_2(L)}=O_b(\theta_b^h).
\]
Among the targets counted by \(A_2(L)\), the proportion with any shorter ancestor is \(O_b(\theta_b^h)\).
\end{theorem}

\subsection{The same-width graph}
For \(\N\N\), start at \(S_0=\{00\}\) in~Table~\ref{tab:nn}.
At the leading pair \(s>0\), so the possible leading digits
are \(2,\ldots,b-1\). An even one leads to \(S_0\) and an odd one
to \(\{01\}\). For even \(b\) the graph on nonempty subsets consists
of all 15 subsets. For odd \(b\) the accessible family is
\[
 \bigl\{\{00\},\{01\},\{10\},\{11\},\{01,10\},\{00,11\}\bigr\}.
\]
In each case these states communicate. For a direct check, iterate
the four digit classes \(0\), positive even and odd digits below
\(b-1\), and \(b-1\), omitting any absent class. The maximum
distances from and to \(S_0\) are respectively \(6,4\) for even
bases and \(3,3\) for odd bases, including \(b=3\). Digit 2 loops at
\(S_0\), so the adjacency matrix \(T_b\) is primitive.

Every row of \(T_b\) sums to \(b\) except \(\{10\}\), which loses
digit zero. Its own diagonal entry vanishes. Let \(w\) be the column with
entry \(b-1\) at \(\{10\}\) and \(b\) elsewhere. The ratio
\((T_bw)_i/w_i\) is \(b\) at \(\{10\}\) and at least
\(b-\lfloor b/2\rfloor/b\) on every other row, since at most
\(\lfloor b/2\rfloor\) letters lead into \(\{10\}\).
The positive left Perron vector therefore gives
\(b-\tfrac12\le\lambda_b<b\) for the Perron root of \(T_b\).

Write \(l_b\) for the row of leading counts. For even \(L\) a
subset accepts if it contains \(00\) or \(11\), giving column \(w_0\).
For odd \(L\), \(w_1\) counts the distinct choices of \(2y<b\)
for which \(2x+a=be+y\) for a digit \(x\) and a cut \(ae\) in
the subset. Both columns are positive at \(S_0\). Hence
\(l_bT_b^{h-1}w_r\) has the claimed main term. Every other
two-step target ends in \(\G\) or follows \(\G\N\).
Lemma~\ref{l:one} bounds the former count by \(O_b(2^h)\), and
Theorem~\ref{t:gn} and~\eqref{eq:gap} bound the latter by
\(O_b(\rho_b^h)\).

\subsection{A forbidden word at depth three}
\begin{lemma}\label{l:six-all}
The word \uu{} in the first \(h-1\) digits of \(P\) implies
\(H(P)\le2\). Its extension \uuu{} labels a loop at \(S_0\)
in the \(\N\N\) graph.
\end{lemma}
\begin{proof}
A final gain is excluded by the isolated 1. The suffix \(\G\N\)
is excluded by \texttt{0020} and Lemma~\ref{l:local}. The remaining
three-step routes end in \(\N\N\). Look at their penultimate layer
in~Table~\ref{tab:nn}. After \texttt{00} only \(00,11\) are possible,
and \texttt{20} preserves each. Starting at \(11\), \texttt{10}
would reach \(10\), which has no successor on 0. The other possibility starts at
\(00\) even before the two zeros. To read \texttt{00201} it must
receive raw sums \ww{}. No preceding layer, whether \(\G\) or
\(\N\), can emit them by Lemma~\ref{l:local}. This last argument
excludes the word even from arbitrary cuts in the two intermediate
layers of \(\N^3\) or \(\G\N^2\).

Finally \texttt{0020} fixes \(S_0\), and the last three digits of
\uuu{} take \(00\to01\to10\to00\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{t:three-all}]
Among the \(\N\N\) targets, every three-step target avoids the
loop in Lemma~\ref{l:six-all} on the interior pairs through position
\(h-1\), numbered from one. Lemma~\ref{l:avoid} gives the required
gap. The other two-step routes already have smaller rate.
A shorter ancestor is either at least three steps away or gives a
suffix \(\G\) or \(\G\N\), proving the last assertion.

For first visits, every reachable target of length at least two
has a nonpalindromic parent obtained by splitting its leading pair
as \((p_0,0)\), so \(S_1=A_1\). Every \(\N\N\) history
\(x\mapsto y\mapsto P\) can be given a nonpalindromic seed by
splitting the first raw sum of \(x\) in the same way, since it is in
\([1,b-1]\). A palindromic \(y\) has all digits \(<b/2\), as its
last addition is carry-free. There are \(O_b(\lceil b/2\rceil^h)\)
such \(y\). Together with the bounds on the other routes this gives
the same main term for \(S_2\).
\end{proof}

\paragraph{The decimal rate.}
Put \(T=T_{10}\) and \(\lambda=\lambda_{10}\). The transition rule in
Table~\ref{tab:nn} specifies all 225 entries of \(T\). With
\(v=(T+I)^{1700}\one\), the minimum and maximum of \((Tv)_i/v_i\)
bound the Perron root. Integer arithmetic gives
\[
 9.93720750784<\lambda<9.93720750785 .
\]

\section{Targets with shorter ancestors}\label{s:short}

The last gain reduces the search for shorter ancestors to five
decimal routes. We count the targets of \(\G\N\) exactly
and show that the four other routes together contribute an
exponentially smaller number of distinct targets. Write \(\rho=\rho_{10}\)
and \(\beta_r=\beta_{10,r}\). Let \(B_L^{(2)}\)
consist of the palindromes with an ancestor of at most \(L-2\) digits.

\begin{theorem}\label{t:short}
For \(L=2h+r\) one has
\[
 |B_L|=G_{10}(L)+O(6.53^h)=\beta_r\rho^h+O(6.53^h),
 \qquad |B_L^{(2)}|=O(\eta^h)\quad\text{for some }\eta<\rho .
\]
\end{theorem}

\subsection{Projecting the last gain}
By Theorem~\ref{t:horizon} it suffices to count the five routes
\(\G,\G\N,\ldots,\G\N^4\). The first has at most \(2^{h-1}\)
targets by Lemma~\ref{l:one}, since the outer bit is fixed.
The second is counted exactly by Theorem~\ref{t:gn}. To bound each
remaining route \(\G\N^{m+1}\) with \(1\le m\le3\), keep the \(m\)
carry pairs for the intermediate \(\N\)'s and replace the gain
triple \((a,e,z)\) by its phase \(i=z+a-e\). There are
\(12\cdot4^m\) such states.

For each projected state try every compatible triple and every raw
sum in~\eqref{eq:col}. Pass the gain output through the \(m\) layers
as in Section~\ref{s:carry}. Keep each distinct pair
\[
   (\text{output digit below 10},\ \text{projected destination})
\]
once per state. Let \(D_m\) count these edges. A path can change
representatives of its phase between steps, and a word can label
several paths. Both effects give upper bounds. The following
entrywise tests use only integer addition and multiplication.
\begin{equation}\label{eq:proj}
   100D_m^{24}\one\le653D_m^{23}\one,\qquad m=1,2,3.
\end{equation}
Multiplying by further powers shows that the path counts are
\(O(6.53^h)\), including the bounded number of center choices.
Since \(|\rho_{10,1}|<6.53<\rho\), this proves the first asymptotic
estimate.

For \(m=1,2,3\) the respective numbers of states and edges are
\((48,302)\), \((192,1\,212)\) and \((768,4\,856)\).

\subsection{A forbidden word for histories with two gains}
For the second assertion of Theorem~\ref{t:short}, only histories
whose last gain is followed by a single \(\N\) remain to be treated.
Starting at the penultimate gain, their suffix is
\(\G\N^t\G\N\) with \(0\le t\le4\). Consider
\[
    W=\texttt{0999909988990997746299671253}.
\]
It labels a loop from 0 to 0 in \(M\), as one can check by replacing
\(i\) by \(d-i\) at each digit \(d\). Yet none of these five suffixes
can read \(W\) from any cut. Start with the \(40^2 4^t\) atoms,
allowing arbitrary pending digits in the two gains. At each digit,
apply~\eqref{eq:col} through the layers and take the union of
successors emitting that digit. For \(t=0,1,2,3,4\) the set first
becomes empty at digit \(9,16,16,27,28\) of \(W\), respectively.

All of the first \(h-1\) target digits come from full pairs in
the \((L-2)\)-digit seed of this suffix. Consequently the path in
\(M\) after the first two letters must avoid the loop through
position \(h-1\). Lemma~\ref{l:avoid} gives a strict exponential
gap. This finishes the proof of Theorem~\ref{t:short}.

\section{The third and fourth generations}\label{s:fourth}

Four length-preserving additions in decimal require three intermediate
layers. Their six carry bits give 64 atoms and hence up to \(2^{64}\)
sets. We show that every nonempty set occurs by constructing digit
strings that add or remove specified atoms. This proves primitivity
without listing the states and allows us to bound the growth rate
using a smaller graph.

\subsection{Reachable sets of carries}
\begin{theorem}\label{t:sets}
Let \(b=10\), \(m\in\{2,3\}\) and \(q=2^m\). On the route \(\N^{m+1}\),
each of the \(2^{q^2}-1\) nonempty sets of atoms is reachable after the
leading digit \(q\). These sets form a primitive graph.
\end{theorem}

\begin{proof}
Encode the low and high carry bits of the \(m\) intermediate layers,
indexed from the seed to the target, as
\[
 A=\sum_{j=0}^{m-1}2^{m-1-j}a_j,\qquad
 E=\sum_{j=0}^{m-1}2^{m-1-j}e_j .
\]
Write \(r_j\) for the raw sum entering layer \(j\), with \(r_m=d\)
the emitted digit. Write \(A',E'\) for the corresponding carry
integers after this digit. Summing
\(r_{j+1}=2r_j+a_j+u_j-b(a'_j+e_j)\) through the layers gives
\[
    d=q r_0+A+E'-b(A'+E).
\]

Call a step regular when \(a'_j=e_j\) at every layer.
Working backwards from \(d\), the regular inverse is
\[
 r_j=be_j+\left\lfloor (r_{j+1}-a_j)/2\right\rfloor,\qquad
 u_j\equiv r_{j+1}-a_j\pmod2 .
\]
Its candidate successor and seed sum are
\[
 P_d(A,E)=(E,d-A+2bE\bmod q),\qquad
 r_0=\lfloor(d-A+2bE)/q\rfloor .
\]
Each \(P_d\) is a permutation. For \(q-2\le d\le b-1\), after
\(k\) backward layers the extremes of the regular formula are
\[
 \left\lfloor\frac{d+1}{2^k}\right\rfloor-1,\qquad
 2b-\left\lceil\frac{2b-d}{2^k}\right\rceil .
\]
They come from using only \(10\) or only \(01\), respectively.
For \(k<m\) the values are in \([0,2b-3]\), with zero possible
only at \(k=m-1\). From a value in \([1,2b-3]\) the inverse never
produces \(b-1\). A nonregular step requires its output to be
\(b-1\), by~\eqref{eq:col}. It follows that for
\(q-1\le d\le b-2\) the whole transition is \(P_d\). For \(d=q-2\)
it is \(P_d\) with the single deletion \((q-1,0)\), where the seed
sum is \(-1\). For \(d=b-1\) every regular edge is present.

Since \(q\le b-2\), both \(P_{q-1}\) and \(P_q\) occur. They
generate all translations. Indeed \(P_qP_{q-1}^{-1}\) translates
by \((0,1)\), and conjugating by \(P_q\) gives \((1,2b)\).
Inverses of permutations are available as positive powers.
We can therefore realize any \(P_d\) and its inverse. Following
the digit \(q-2\) by \(P_{q-2}^{-1}\) gives a deletion fixing all
other atoms. Conjugating by translations supplies any single deletion.

For enlargement use digit \(b-1\). If the last intermediate layer
has \(a_{m-1}e_{m-1}=01\), the extra edge of Table~\ref{tab:nn}
changes the new low bit from 1 to 0 and feeds \(b-1\) backwards.
The preceding layers can all be regular. Thus the change in \(A'\)
is \(-1\) and the raw sum identity makes the change in \(E'\)
equal to \(-b\bmod q\). Following this digit by \(P_{b-1}^{-1}\)
gives the identity together with an extra edge of displacement
\((-b,-1)\). Conjugation by \(P_q\) gives \((-1,-b)\) as well.
Translations put either edge at any prescribed atom. The two
displacements generate \((\mathbb Z/q\mathbb Z)^2\), since the
second gives arbitrary first coordinates and their combination
gives \((0,b^2-1)\), where \(b^2-1=99\) is odd. In this finite group
the directed edges therefore connect all atoms strongly. Any nonempty
proper subset can be enlarged without losing atoms, until it contains
every atom.

The leading digit \(q\) leaves exactly the zero singleton, with
\(r_0=1\). By enlarging and deleting we can pass from any nonempty set
to any other. The zero singleton loops on digit 0, so the graph is
primitive.
\end{proof}

The zero singleton accepts the center digit 0 at both parities, so both
center columns are nonzero and Lemma~\ref{l:avoid} gives the number of
distinct targets on this route a positive leading term. Also,
among the distinct targets on this route, the fraction admitting
a history on the route with an earlier palindrome is exponentially
small. A visit to a singleton with all high
carry bits 1 certifies a carry in each intermediate addition.
By Lemma~\ref{l:one} none of their outputs can be palindromic.
A visit to the zero singleton followed by digit \(q\) forces
\(r_0=1\), so the seed too is asymmetric. Lemma~\ref{l:avoid}
applies to both events.

\subsection{A forbidden word at depth four}
\begin{lemma}\label{l:ten-all}
In decimal, an occurrence of \vv{} within the first \(h-1\)
digits implies \(H(P)\le3\). In the \(\N^3\) graph, \vvv{} is a
loop at the zero singleton.
\end{lemma}
\begin{proof}
A final gain is excluded by the isolated 1, and \(\G\N\) by
\texttt{0040}. For a suffix \(\N\N\), follow its intermediate
layer as in Lemma~\ref{l:six-all}. The initial zeros leave \(00\)
or \(11\), the next six even digits preserve them, and \(11\)
has no continuation on \texttt{10}. The surviving state \(00\) requires
the input \texttt{00201010} on the first eight digits. A preceding gain
cannot supply \texttt{0020}. If the preceding layer preserves
length, it and the layer before it cannot supply \uu{}, by the
arbitrary-cut assertion in Lemma~\ref{l:six-all}. These cases
cover every four-step history.

Conversely, from the zero singleton in \(\N^3\) the first eight
digits return both layers to \(00\). The next three digits
\texttt{101} take the second layer through \(01,10,00\), asking
the first for \(0,10,0\). The first layer ends at \(00\).
\end{proof}

\subsection{The decimal rates}
By Theorem~\ref{t:sets} the \(\N^3\) and \(\N^4\) graphs have
\(65\,535\) and \(2^{64}-1\) nonempty states. Denote their Perron
roots by \(\mu,\nu\), respectively. We claim
\begin{equation}\label{eq:rates}
 9.88074100<\mu<9.88074104,\qquad 9.63<\nu<\mu .
\end{equation}
For the first graph, with adjacency matrix \(T^{(3)}\), start at
\(v_0=10^{15}\one\) and set
\(v_{j+1}=\lfloor T^{(3)}v_j/10\rfloor\) entrywise.
Integer multiplication gives \(v_{400}>0\) and
\[
 988074100\,v_{400}<10^8T^{(3)}v_{400}<988074104\,v_{400}.
\]
Multiplying by the positive left Perron vector proves the bounds.

For the lower bound on \(\nu\), use only the \(43\,744\) nonempty
sets of at most three of the 64 atoms. Let \(I_d(X)\) be the true
successor of \(X\) on digit \(d\). Start at \(v_0(X)=1\) on these
sets and \(v_j(\varnothing)=0\) throughout. Iterate
\[
 v_{j+1}(X)=\sum_{d=0}^9
     \max_{\substack{Y\subseteq I_d(X)\\|Y|\le3}}v_j(Y).
\]
If \(X\subseteq X'\), then \(I_d(X)\subseteq I_d(X')\). Every
choice for \(X\) is therefore available for \(X'\), so \(v_j\) is
nondecreasing under inclusion. It suffices to maximize over sets
of size \(\min(3,|I_d(X)|)\). The finite check is
\(100v_{40}>963v_{39}>0\) on nonempty sets. Fix one maximizing
choice at the last iteration for every state and digit. The resulting
matrix, with empty transitions omitted, has growth rate greater
than \(9.63\) by the displayed test. Every surviving word also
survives in the full graph, by monotonicity of the image maps.
Thus the full graph has growth rate at least that of the restricted graph.

All routes with a gain lie in \(B_L\), whose rate is smaller by
Theorem~\ref{t:short}. Thus both Perron roots give the claimed
asymptotics for \(A_k,S_k\) at \(k=3,4\). By Lemma~\ref{l:ten-all},
a target of height at least four must avoid the indicated loop
in the \(\N^3\) graph up to a bounded end segment. Applying
Lemma~\ref{l:avoid} gives \(\nu<\mu\). This proves~\eqref{eq:rates}
and Theorem~\ref{t:main} up to the fourth generation.

\section{Why generations five and six have the same rate}\label{s:plateau}

Every decimal history of at least five steps contains a gain, by
Theorem~\ref{t:horizon}.
There are two exceptional sets of \emph{targets}. The first
consists of those admitting a history with at least two gains.
The second consists of those admitting a history in which
the last gain is followed by zero or at least two
length-preserving steps. By Theorem~\ref{t:short} and the bounds in
Section~\ref{s:short}, the number of distinct targets in their
union is \(O(\eta^h)\) for some \(\eta<\rho\).
For a target outside this union, any history of five or six steps
must follow, respectively,
\[
  \N^3\G\N\qquad\text{or}\qquad \N^4\G\N .
\]
A seven-step history outside the union would require five
consecutive \(\N\) steps. This proves the bound on \(A_7\)
in Theorem~\ref{t:main}.

A target on \(\G\N\) need not admit the extra initial additions.
To prove that the growth rate stays at \(\rho\), we will exhibit
sets of carries from which every continuation in the ten-phase
graph remains possible. A fixed block of digits brings surviving
paths to one such set, regardless of their earlier carries.

\subsection{Following a phase path with extra carries}
Fix \(a=3\) or \(4\) and consider the route \(\N^a\G\N\).
At phase \(i\) of \(M\), the possible atoms belong to
\[
 X_i=\{00,01,10,11\}^a\times\core_i .
\]
For \(i+j<10\), let \(\Phi_{ij}(Y)\) be the set of successors in \(X_j\)
of a subset \(Y\subseteq X_i\) on digit \(i+j\). To form it, pass
the seed sum through the \(a\) layers by~\eqref{eq:col}. For gain
carry bits \(c,e\) the pending digit is \(i+e-c\) and the raw sum
entering the gain must be \(j+9e\), by~\eqref{eq:phase}. The
gain's two new carry bits determine its new pending digit.
The exterior uses all zero pairs in the first \(a\) layers,
\((0,1,1)\) in the gain, and a positive seed sum.

The first two target digits \(x,y\) must satisfy
\(1\le x\le y\le9\), as in Theorem~\ref{t:gn}. Applying the rule
twice gives a subset of \(X_{y-x}\), possibly empty.
From then on the target determines all phases. We retain only
ordinary phase edges, since the exceptional state in the
\(\G\N\) graph cannot close. Centers are tested as follows.
\begin{itemize}
\item For an even-length seed, the two bits in each carry pair
must agree. Different layers may have different pairs. The
target center digit is \(2i\), requiring \(i\le4\).
\item For an odd-length seed, try each possible middle digit, passing
it through the \(a\) layers and the gain by the middle-column rule
in Section~\ref{s:carry}. The output plus the pending digit must be
the prescribed final pair digit in \(\{i,\ldots,9\}\).
\end{itemize}

\subsection{Carry sets that survive extensions}
A forward family records sets of carries that suffice for continuing
towards the center along every phase path.

\begin{lemma}\label{l:cert}
For each \(a\in\{3,4\}\) there are nonempty families
\(\past_i\) of nonempty subsets of \(X_i\), one per phase, such that
on each edge \(i\to j\), every \(\Phi_{ij}(F)\) with
\(F\in\past_i\) contains a member of \(\past_j\).

Starting at phase 0, a block of \(m\) ones alternates between
phases 1 and 0. Call this block the \emph{reset}. It maps each
singleton in \(X_0\) either to the empty set or to the same set
\(U\subseteq X_0\). This set contains a member of
\(\past_0\) and the atom \(o\) with every carry and pending digit
zero. Both \(\{o\}\) and the set after the leading letters
\(\texttt{88}\) map to \(U\). Two more ones preserve \(U\).

There exists a path from \(o\) to \(o\) reading \(\ell\) ones on
which each initial \(\N\) receives a raw sum of at least ten at some position, and
the gain receives a sum outside \(\{0,11\}\) at some position.
These positions may differ. Table~\ref{tab:reset} gives the
parameters of the construction.
\begin{resulttable}{tab:reset}{Carry sets for the decimal
route \(\N^a\G\N\). Family sizes are summed over the ten phases.
The reset and loop lengths count digits equal to 1.
The set \(U\) contains the surviving atoms after the reset.}
\begin{tabular}{crrrr}
\toprule
Initial steps \(a\)&Forward sets&Reset \(m\)&Atoms in \(U\)&Loop \(\ell\)\\\midrule
3&165&18&150&10\\
4&3\,227&26&571&18\\\bottomrule
\end{tabular}
\end{resulttable}
\end{lemma}

\begin{proof}[Finite verification]
Start the family with \(X_0\) at phase 0 and insert the image of each
set along each outgoing edge. At a given phase, skip any candidate
that contains a stored member. Upon insertion, remove its stored
strict supersets. This suffices because images preserve inclusion.
If \(Y\subseteq Z\), a member contained in the image of \(Y\)
is also contained in the image of \(Z\).

Process new sets until no insertion is needed. Each insertion
strictly enlarges the collection of sets containing a stored
member, so the procedure terminates in this finite universe.
On the final family, check the stated inclusions directly. This
certifies them independently of the order of insertion.

For the repeated ones, iterate \(\Phi_{10}\Phi_{01}\) a total of \(m/2\)
times on each singleton in \(X_0\) and on the set after \(\texttt{88}\).
Here the subscripts denote phase edges \(1\to0\) and \(0\to1\).
For the last test attach \(a+1\) initially zero bits to \(o\).
Set a bit when its raw sum condition occurs, retaining all pairs of
an atom and a bit pattern. After \(\ell\) letters \(o\) occurs with
all bits set. This certifies a single loop satisfying all the
marking conditions.
\end{proof}

\subsection{From the finite tests to the asymptotics}
Use the deterministic graph on pairs \((i,Y)\) with
\(\varnothing\ne Y\subseteq X_i\). From \((0,U)\) every phase path
survives, because each successive set contains a member of the
forward family. From any state reached this way take the edge to 0
and then the reset. Its image is nonempty and hence is \(U\).
Thus the states reachable from \((0,U)\) form a closed communicating
class. The reset itself and the edge \(0\to0\) followed by the
reset give returns of lengths \(m\) and \(m+1\), proving primitivity.

Every state in this class over phase \(i\) has exactly one outgoing
edge over each \(i\to j\) of \(M\). Giving the state weight
\(\mathbf v_i\), where \(\mathbf v\) is the positive eigenvector
of Theorem~\ref{t:gn},
therefore gives a positive right eigenvector of eigenvalue \(\rho\).
The class is reachable from a legal start and accepts both parities
at \(U\) via \(o\). Every path staying outside the class avoids the
reset. Its phase path and initial state determine it, so
Lemma~\ref{l:avoid} on \(M\) gives a strictly smaller rate outside
the class. The full finite matrix is block triangular with a simple
dominant eigenvalue \(\rho\). Its spectral projection gives
\(d_{a+2,r}\rho^h\) with positive coefficient and exponentially
smaller error. In particular \(d_{a+2,r}\in\mathbb Q(\rho)\).

For first visits consider a block of \(2m+\ell\) ones starting at
phase 0 on a successful path. The first reset can reach \(o\),
the next \(\ell\) letters can follow the marked loop, and the last
reset can reach the original atom at the end of the block. The
rest of the path is unchanged. The marks exclude palindromes at
all intermediate steps by Lemma~\ref{l:one}. The exterior raw sum
of the seed is at most \(\lfloor18/2^a\rfloor\) by repeated doubling.
It is positive and can be split unequally. The modified history is
therefore a first visit. Lemma~\ref{l:avoid} bounds the number
of targets avoiding this block by \(O(\eta^h)\) for some \(\eta<\rho\).
Thus the first-visit restriction preserves the leading term at
each of depths five and six.

\section{What the inverse tree tells us about a forward orbit}

If a \(d\)-digit decimal seed reaches a palindrome of length
\(L\ge d+2\), that palindrome belongs to \(B_L^{(2)}\).
By Theorem~\ref{t:short}, the fraction
\(\lvert B_L^{(2)}\rvert/\lvert B_L\rvert\) decays exponentially.
In particular, any palindrome of at least five digits on the
orbit of \(196\) must belong to this smaller set.

This restriction alone gives no probability for a hit on a fixed
orbit. Whether the decimal orbit of \(196\) ever reaches
a palindrome remains open \cite{mathworld}.

Theorem~\ref{t:main} determines the behavior of
\(A_{k+1}(L)/A_k(L)\) for \(1\le k\le6\) in decimal. Does this
ratio stay bounded away from zero as \(L\) grows for any \(k>6\)?
Can this happen at infinitely many depths in a fixed base?

\paragraph{Code availability.}
The finite verifications use only exact integer and rational
arithmetic. Programs reproducing all of them with the Python standard
library are available in the
\href{https://github.com/bogdan27182/lychrel-paper}{GitHub repository}
for this paper.

\paragraph{Use of generative AI.}
We used generative AI systems to develop and review the proof.
We directed the search, checked the proof and take full
responsibility for the manuscript.

\authoraddresses

\begin{thebibliography}{9}
\bibitem{ando} Ando,
\href{https://github.com/nkc-daiki/196-carry-asymmetry/blob/756adc6f3bd939c8616326f43209f39d6b44decf/paper.tex}{\emph{Carry
Asymmetry, Palindrome Characterization, and Conditional Non-Convergence in
the Reverse-and-Add Process}}, preprint, 23 February 2026.
\bibitem{gris5} R.~E. Griswold,
\href{https://www2.cs.arizona.edu/icon/oddsends/versum/Versum05.pdf}{\emph{Versum
Palindromes}}, University of Arizona, 1996, revised 1999.
\bibitem{gris7} R.~E. Griswold,
\href{https://www2.cs.arizona.edu/icon/oddsends/versum/Versum07.pdf}{\emph{Versum
Predecessors}}, University of Arizona, 1996, revised 1999.
\bibitem{gris8} R.~E. Griswold,
\href{https://www2.cs.arizona.edu/icon/oddsends/versum/Versum08.pdf}{\emph{Versum
Bimorphs}}, University of Arizona, 1996, revised 1999.
\bibitem{rss} A.~Rajasekaran, J.~Shallit and T.~Smith,
Sums of palindromes: an approach via automata, in
\emph{35th Symposium on Theoretical Aspects of Computer Science},
LIPIcs \textbf{96} (2018), article 54, 1--12.
\href{https://doi.org/10.4230/LIPIcs.STACS.2018.54}{doi:10.4230/LIPIcs.STACS.2018.54}.
\bibitem{trigg} C.~W. Trigg, \href{https://www.jstor.org/stable/2688651}{More on
palindromes by reversal-addition}, \emph{Mathematics Magazine} \textbf{45}
(1972), 184--186. doi:10.1080/0025570X.1972.11976231.
\bibitem{trigg2} C.~W. Trigg, Versum sequences in the binary system,
\emph{Pacific Journal of Mathematics} \textbf{47} (1973), 263--275.
\href{https://doi.org/10.2140/pjm.1973.47.263}{doi:10.2140/pjm.1973.47.263}.
\bibitem{mathworld} E.~W. Weisstein,
\href{https://mathworld.wolfram.com/LychrelNumber.html}{\emph{Lychrel Number}},
MathWorld.
\bibitem{yu} Y.~Yu, \emph{The Base-10
Lychrel Problem (OEIS A023108): A Uniform Bound on Early Palindrome
Hits}, Zenodo preprint, 4 December 2026.
\href{https://doi.org/10.5281/zenodo.24807515}{doi:10.5281/zenodo.24807515}.
\end{thebibliography}
\end{document}